\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}

\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\AX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\V}{\mathbb V}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}

\newcommand{\AJ}{\operatorname{AJ}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\parab}{\mathrm{par}}
\newcommand{\dd}{\mathrm d}
\newcommand{\dlog}{\dd\log}
\newcommand{\gm}{\mathbb G_m}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Graph cycles and analytic continuation of a period kernel in black hole scattering},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Graph cycles and a scattering kernel]{Graph cycles and analytic continuation of a period kernel in black hole scattering}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
We construct a homologically trivial graph correspondence whose Abel--Jacobi map integrates a period kernel from fifth post-Minkowskian scattering. Its class in the rational Griffiths group is nonzero away from a countable set. The full parabolic cohomology is a two-dimensional summand of the fixed fourfold. We classify rational admissible extensions by the threefold variation with constant quotient of weight four. The relative construction represents them all, and Tate quotients of this weight split. We identify the odd part of the static period with a discontinuity of the high-energy period and derive a reciprocal identity for the primitive. An even basis given by gamma integrals has an explicit determinant. With the static normalisation specified here, the structure series has exactly one pole on the open physical interval while the period stays positive. We prove that it is the nearest complex singularity in the static expansion variable, give its position with rational bounds and determine the local monodromy of all twenty auxiliary functions.
\end{abstract}
\maketitle

\section{Introduction}
One of the integration kernels in the radiative part of the fifth post-Minkowskian calculation of Driesse et al.\ \cite[Eq.~(S.80s)]{Dr} is
\[
                     G_{19}'(x)=\frac{\varpi_0(x)}{x}.
\]
Here $\gamma=(x+x^{-1})/2$ is the relative Lorentz factor and $0<x<1$. The static endpoint is $x=1$. The period $\varpi_0$ is a solution of a fourth-order homogeneous equation. We study the primitive for every choice of solution. Making this choice explicit separates a question about the periods from the boundary data of the full scattering problem.

Put $z=x^4$, $D=z\,d/dz$, and
\begin{equation}\label{L}
 L=D^4-z(D+1/2)^4,\qquad
 F(z)=\sum_{n\ge0}h_n^4z^n,\qquad h_n=4^{-n}\binom{2n}n .
\end{equation}
The operator of \cite[Eq.~(5)]{Dr} sends $x f(x^4)$ to $256x(Lf)(x^4)$. Our $z$ is $256$ times the variable in \cite[Eq.~(10)]{KN}. With a regular base point $x_{\rm b}$ on the chosen branch we write
\[
  G_{19,f}(x)-G_{19,f}(x_{\rm b})=\int_{x_{\rm b}}^{x} f(v^4)\,dv
       =\frac14\int_{x_{\rm b}^4}^{x^4} z^{1/4}f(z)\,\frac{dz}{z},
       \qquad Lf=0 .
\]
This formula specifies the fourth-root source. The solution $F$ is holomorphic at zero and has value one there. It is the Hadamard square of the series of $2K(z)/\pi$, where $K$ uses the elliptic parameter. The coefficient $h_n^4$ is also the return probability at time $2n$ for four independent symmetric signs at each step, as in \cite{PG25}. Here the physical variable belongs to scattering. The bound-orbit period problem of \cite{PG13} uses a different variable and boundary data.

\subsection{A cycle for the primitive}
Let $E$ be the smooth completion of $r^2=1-w^4$ and put $A=E^4$. We resolve the map $x=\prod_{j=1}^4 w_j$ from $A$ to $\PP^1$. Denote the smooth fibres over $S=\gm\setminus\mu_4$ by $Y_x$, with their maps $j_x:Y_x\to A$. Let $\rho_j$ multiply $w_j$ by $i$ and fix $r_j$ and the other coordinates. Write $\rho^k=\prod_j\rho_j^{k_j}$. We use the correspondence
\begin{equation}\label{projector}
 e=\frac{1}{256}\sum_{k\in(\Z/4)^4}
 \big(i^{\sum k_j}+i^{-\sum k_j}\big)\Gamma_{\rho^k}
       \ \in\CH^4(A\times A)_{\Q}.
\end{equation}
The cycle is defined with rational coefficients. Its Galois invariance also gives descent from $\Q(i)$ to $\Q$ after taking the normalised trace.

\begin{theorem}\label{main}
The cycles
\[
  Z_x=(1\times e)_*\Gamma_{j_x}\in\CH^4(Y_x\times A)_{\Q}
\]
are homologically trivial. Write $\eta=\bigwedge_j dw_j/r_j$. There is a rational three-cycle $\delta_x$ on a simply connected neighbourhood of any interval in $0<x<1$, transported in homology, for which the following holds. Let $\alpha_x$ be its Poincaré dual, with $\int_{Y_x}\lambda\wedge\alpha_x=\int_{\delta_x}\lambda$. In the chain convention for the Abel--Jacobi functional, continuous lifts satisfy
\begin{equation}\label{ajmain}
 \AJ(Z_x)(\eta\wedge\alpha_x)-\AJ(Z_{x_{\rm b}})(\eta\wedge\alpha_{x_{\rm b}})
      =\frac{(2\pi i)^3}{64}\int_{x_{\rm b}}^{x} F(v^4)\,dv .
\end{equation}
The two forms on the product are pulled back from their respective factors. Complex linear combinations of transported cycles give the same identity for every solution $f$ of \eqref{L} in place of $F$. For all but countably many $x\in(0,1)$, the cycle $Z_x$ has nonzero rational Abel--Jacobi image.
\end{theorem}

The auxiliary factor $A$ has a precise role. The rank-two rational summand $M=eH^4(A,\Q)$ has types $(4,0)$ and $(0,4)$. Write $\V$ for the rank-four summand of the third cohomology of $Y_x$ constructed below and $\omega_x$ for its holomorphic form, normalised by $dx\wedge\omega_x=64\eta$ on the total space, with the pullback implicit. Put
\[
 H^1_{\parab}(S,\V)=\im\big(H^1_c(S,\V)\longrightarrow H^1(S,\V)\big).
\]

\begin{theorem}\label{obstruction}
Under the automorphism $x\mapsto ix$ lifted by $\rho_1$, the $i$ and $-i$ eigenspaces of $H^1_{\parab}(S,\V_\C)$ have dimension one each. Together they are the image of $M$ as a rational Hodge structure under pullback and the Leray edge map. The class of $x\,\omega_x\,d\log z$ spans the first line, of type $(4,0)$. The conjugate line has type $(0,4)$. No nonzero class of this rational summand is the invariant of an admissible extension of a Tate object by $\V$, for any Tate twist.
\end{theorem}

Theorem~\ref{classify} below identifies the full parabolic cohomology with $M$ and classifies all extensions with constant quotient of weight four. The obstruction for arbitrary twists concerns the topological invariant of the extension. It does not rule out other geometric descriptions of a scalar function. Our cycle is an ordinary codimension-four cycle on a sevenfold. The additional factor supplies the dual of the missing Hodge type.

\subsection{Two local choices in the scattering calculation}
The two expansions in \cite[Supplement, \S III]{Dr} are chosen separately. Near $x=0$ the first period is $xF(x^4)$. Near $x=1$ the static period is holomorphic and has different data. We use the jump of the first choice to determine exactly the odd part of the second in rapidity. This gives a relation among values of the primitive at reciprocal arguments. It also yields finite parts for two neighbouring kernels. The analytic continuation below always starts from a specified germ.

The structure series is sensitive to this choice. From the static first period and structure series printed in \cite[Eq.~(S.40)]{Dr} we obtain a single real pole, at relative speed $0.8845244856524\ldots$ in units of the speed of light. Theorem~\ref{onepole} proves uniqueness using an analytic tail bound and a finite interval computation. Theorem~\ref{radius} determines the exact Taylor radius and the leading asymptotic of the coefficients. Remark~\ref{conventions} specifies a discrepancy in the companion data and the convention used throughout. The basis at zero gives a structure series strictly between zero and one on the same interval. Theorem~\ref{regularise} identifies which auxiliary primitives are locally regular after one integration constant is chosen. These results describe ingredients of the radiation calculation at first self-force order. They make no prediction of a pole in the radiated energy, recoil or scattering angle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[node distance=6mm and 7mm]
\node[outside] (eq) {Period equation and $G_{19}$ kernel};
\node[inside,right=of eq] (geom) {Fibration on $E^4$ and its character};
\node[result,right=of geom] (cycle) {Graph cycle and Tate obstruction};
\node[inside,below=of eq] (jump) {Discontinuity and Mellin transform};
\node[result,below=of geom] (odd) {Reciprocal identity for the primitive};
\node[result,below=of cycle] (even) {Even periods and determinant};
\node[outside,below=of jump] (data) {Static data and auxiliary equations};
\node[inside,below=of odd] (rig) {Taylor and residue bounds};
\node[result,below=of even] (pole) {Single pole and local regularisation};
\draw[arr](eq)--(geom);
\draw[arr](geom)--(cycle);
\draw[arr](eq)--(jump);
\draw[arr](jump)--(odd);
\draw[arr](odd)--(even);
\draw[arr](data)--(rig);
\draw[arr](even)--(rig);
\draw[arr](rig)--(pole);
\end{tikzpicture}
\caption{The dashed nodes mark inputs from the scattering calculation. The geometric and analytic arguments use the same scalar operator.}
\end{figure}

\subsection{Previous work}
Klemm, Nega, Sauer and Plefka \cite{KN} identified the hypergeometric threefold in the dissipative sector at first self-force order. The calculation of Driesse et al.\ \cite{Dr} supplies the kernel considered here. The scope of this block within the larger set of topologies is described in \cite{Br}. Elmi \cite{Elmi} constructs three-cycles in a fibred product model of Hadamard periods. We use the same hypergeometric period in a fibration on a fixed abelian fourfold. Li, Lian and Yau \cite{LLY} study relative periods and inhomogeneous equations for Calabi--Yau hypersurfaces. Golyshev and Kerr \cite[\S8]{GK} construct higher regulators for the half-parameter hypergeometric family. Kerr \cite[\S3]{Kerr} discusses Frobenius deformations and the distinction between rational and nonrational character data. Our fourth-root character and its conjugate must be kept together over $\Q$.

Bönisch, Klemm, Scheidegger and Zagier \cite{BKSZ} study connection matrices, periods and quasiperiods for hypergeometric Calabi--Yau families at special fibres. Karp and Prilepkina \cite[Theorem~3]{KP} compute hypergeometric jumps in terms of Meijer functions. We use the special fourth-root primitive to determine the orders of its positive integral transforms and to relate the two local conventions of the physical problem. The Fourier basis below gives initial data and derivative bounds for tracking the structure series on the full real interval.

\section{A fibration on a fixed abelian fourfold}\label{fibration}
The two points above $w=0$ and the two above $w=\infty$ on $E$ are unramified for the double cover $w:E\to\PP^1$. The four simple branch points are the roots of $w^4=1$. Thus $E$ has genus one. With $(0,1)$ as origin, multiplication of $w$ by $i$ is an automorphism of order four fixing the origin. It acts on the holomorphic differential $dw/r$ by $i$, giving complex multiplication. Write $E^\circ=w^{-1}(\gm)$, $A^\circ=(E^\circ)^4$ and
\[
   h:A^\circ\longrightarrow\gm,\qquad h=\prod_{j=1}^4w_j,
   \qquad Y_x^\circ=h^{-1}(x).
\]

\begin{lemma}\label{resolution}
There is a smooth projective modification $b:W\to A$, an isomorphism over $A^\circ$, on which $h$ extends to a morphism $\pi:W\to\PP^1$. Over $\gm$ the boundary is a relative normal crossing divisor away from the critical points, all of which are in $A^\circ$. The critical points over $\gm$ are ordinary quadratic points and have values in $\mu_4$. The actions of the rotations $\rho_j$ and the involutions $\iota_j:r_j\mapsto-r_j$ lift to $W$.
\end{lemma}
\begin{proof}
Blow up the intersections of a zero divisor of $w_i$ with a pole divisor of $w_j$ for $i\ne j$, using strict transforms at successive steps. For each ordered pair use the union over all choices of the two points on each factor. These centres are smooth, with disjoint components for each pair. Locally we start with a monomial in distinct boundary coordinates of exponents $1,-1$ times a unit. Blowing up a pair $s,t$ of opposite exponents replaces $s/t$ by $v$ or $1/v$ and gives the exceptional coordinate exponent zero. The strict transforms of the chosen pair are disjoint thereafter. The coordinate charts show inductively that all later centres are intersections of components of a normal crossing divisor. The construction is equivariant for the stated actions.

At the end no coordinates of opposite signs occur together, so the map extends. Near a point originally on the boundary, use $w_j$ or $1/w_j$ themselves as local coordinates for those factors meeting the boundary. The remaining unit depends only on the other factors. At least one exponent of the original local monomial survives in each chart. Over $\gm$ all coordinates with nonzero exponents are invertible, and varying one gives a submersion on each boundary stratum. On $A^\circ$ the only critical points have every $r_j=0$. In coordinates $r_j$ there, the quadratic term of $\log(h/h_0)$ is $-\sum_j r_j^2/4$.
\end{proof}

Set $W_S=\pi^{-1}S$, $Y_x=\pi^{-1}(x)$, $j_x=b|_{Y_x}$. Pullbacks of $\eta$ will still be called $\eta$. Since $\pi$ is smooth over $S$, the equality
\begin{equation}\label{form}
                   dx\wedge\omega=64\eta
\end{equation}
defines a relative holomorphic three-form. To compare with the toric model put
\[
  t_j=\frac{1-r_j}{1+r_j},\qquad
  \Phi(t)=\prod_{j=1}^4\frac{(1+t_j)^2}{4t_j},\qquad
  \Omega=\bigwedge_{j=1}^4\frac{dt_j}{t_j}.
\]
On $A^\circ$ one has $w_j^4=4t_j/(1+t_j)^2$ and
$dt_j/t_j=4\,dw_j/(w_j r_j)$. In particular
\begin{equation}\label{compare}
   z\Phi=1,\qquad \Omega=\frac{256}{x}\eta=d\log z\wedge\omega .
\end{equation}
The group $K=\{(\zeta_j)\in\mu_4^4:\prod_j\zeta_j=1\}$ acts freely by rotation on $Y_x^\circ$. Its quotient is the hypersurface $X_z^\circ=\{1-z\Phi(t)=0\}$ in the torus. Indeed each choice of the first three fourth roots fixes the fourth one. This is a cover of degree $64$. On the quotient $\omega$ is the residue of $\Omega/(1-z\Phi)$, with the defining differential placed first, since $d_t(1-z\Phi)=-d\log\Phi$ on the fibre.

\subsection{The rank-four summand}
Let $\epsilon$ denote the product of the $K$-average and the four commuting projectors $(1-\iota_j^*)/2$. The rotations and involutions commute. We compute the rank on the open fibre before passing to the projective family.

\begin{lemma}\label{rank}
For $x\in S$, $H^j(Y_x^\circ,\Q)^\epsilon$ vanishes for $j\ne3$, and $H^3(Y_x^\circ,\Q)^\epsilon$ has dimension four.
\end{lemma}
\begin{proof}
First use just the four sign projectors, denoted together by a superscript $-$. The sheaves $R^j h_*\C$ on $\gm$ are locally constant for $j<3$. Here is the topological justification in this nonproper family. Away from small Milnor balls about the critical points, the resolution of Lemma~\ref{resolution} gives a proper submersion of pairs, including the boundary strata and the transverse spheres of the balls. A local trivialisation preserving these strata is obtained by lifting base vector fields tangent to the boundaries. Removing the divisor thus introduces no vanishing cycles. Inside the balls the nearby fibre retracts to a three-sphere and the special piece is contractible \cite{Milnor}. Excision, or the vanishing-cycle exact sequence, gives isomorphisms under specialisation below degree three, with trivial local monodromy there.

For any rank-one local system $\mathcal L$ on $\gm$, its pullback under $h$ is the external product of the four $w^*\mathcal L$. Each $H^0(E^\circ,w^*\mathcal L)^-$ is zero, since a fixed point of $\iota$ has trivial action on the stalk and a flat section is determined by one value. Künneth gives
\[
                 H^j(A^\circ,h^*\mathcal L)^-=0\quad(j<4).
\]
If some $(R^j h_*\C)^-$ with $j<3$ were nonzero, choose the least such $j$. Twisting by the inverse of a monodromy eigenvalue gives a nonzero global section of that local system. The term in bidegree $(0,j)$ survives in Leray since lower sign sheaves vanish. This contradicts the displayed vanishing. Above degree three the assertion follows from the affine Lefschetz theorem \cite{AF}.

For the Euler characteristic first divide by $K$. The map $s_j=w_j^4$ exhibits the quotient as a finite cover of $\prod s_j=z$ with equations $r_j^2=1-s_j$. The simultaneous sign summand is rank one off the divisors $s_j=1$ and has zero stalks on their union. Hence its compactly supported Euler characteristic is that of the complement. The ambient torus has dimension three. Intersections of fewer than three divisors have Euler characteristic zero, the four triple intersections are points, and there is no quadruple intersection. The answer is $-4$. Duality on the smooth threefold gives the same ordinary Euler characteristic since the projector is self-dual. This proves the claim.
\end{proof}

The class of $\omega$ is in the $\epsilon$ summand. On the compact fibres take the orthogonal complement, for an invariant polarisation, of the kernel of restriction
\[
 (R^3\pi_*\Q)^\epsilon|_S\ \longrightarrow\
           (R^3 h_*\Q)^\epsilon|_S .
\]
Denote this complement by $\V$. A relative ample class averaged over the fibrewise group provides an invariant polarisation by Lefschetz decomposition. The kernel is a subvariation since restriction to the complement of a relative normal crossing divisor is a morphism of variations of mixed Hodge structure \cite{Deligne,Saito}. It has no $(3,0)$ piece by the support description of the kernel, or the weight spectral sequence. Consequently $\omega$ is in $\V_\C$. The same construction identifies $\V$ with the image of restriction. It has rank at most four.

\section{Periods and the differential equation}\label{periods}
We give a calculation on the open model to fix the scale in \eqref{ajmain}. For sufficiently small positive $z$, take four circles in the $t_j$ of a fixed radius strictly between zero and one. Integrating the geometric series yields
\[
 \frac{1}{(2\pi i)^4}\int\frac{\Omega}{1-z\Phi}
       =\sum_{n\ge0}\CT(\Phi^n)z^n=F(z).
\]
Over the first three circles the last variable has a single small pole, a simple root of $1-z\Phi=0$. The apparent pole at $t_4=0$ cancels. The first three circles avoid $-1$, so the separation of the two roots is uniform. Taking the residue, with orientation chosen for the displayed positive constant, gives a three-cycle on $X_z^\circ$. Its full transfer to $Y_x^\circ$ divided by $64$ gives a rational cycle $\delta_x$ with
\begin{equation}\label{normal}
      (2\pi i)^{-3}\int_{\delta_x}\omega_x=F(x^4).
\end{equation}

\begin{lemma}\label{PF}
The variation $\V$ has rank four. Its periods of $\omega$ give the full solution space of \eqref{L} pulled back by $z=x^4$.
\end{lemma}
\begin{proof}
Write $\lambda_j=dw_j/(w_jr_j)$, $\Lambda=\bigwedge\lambda_j$ and $\Lambda_i=(-1)^{i-1}\bigwedge_{j\ne i}\lambda_j$ in increasing order. The forms $\lambda_j$ are regular at the branch points. Let $m$ be a product of some of the $w_j^4$ with $j\ne i$. On the total open space
\[
 \dlog x\wedge\omega=64\Lambda,\quad
 \dlog x\wedge r_i\Lambda_i=(1-w_i^4)\Lambda,\quad
 d(mr_i\Lambda_i)=-2mw_i^4\Lambda .
\]
For the period $P_m=\int_{\delta_x}m\omega$ on any locally flat open cycle, differentiation under the Gauss--Manin connection gives
\[
 \theta(P_m-P_{mw_i^4})=-2P_{mw_i^4},\qquad \theta=x\,d/dx.
\]
Applying this for each index gives $\theta^4P_1=(\theta-2)^4(x^4P_1)=x^4(\theta+2)^4P_1$. The same equation holds on $\V$, since restriction on it is injective and horizontal.

For clarity we check irreducibility after base change. The local exponents at zero are all $0$ and those at infinity all $1/2$. At $1$ the exponents are $0,1,1,2$. There are three independent holomorphic solutions at $1$ since the leading coefficient has a simple zero and substitution of the series determines the coefficient of order $n+3$ from the preceding ones for $n\ge0$, with nonzero multiplier proportional to $(n+3)(n+2)^2(n+1)$. The regular singular recursion converges. Thus $\operatorname{rank}(T_1-1)\le1$ for local monodromy $T_1$. It cannot be zero, since $T_0$ and $T_\infty^{-1}$ have disjoint spectra. For any nonzero proper invariant subspace, $T_1$ is trivial either there or on the nonzero quotient, contradicting those spectra on that subquotient. The covering subgroup contains $T_1$ and $T_0^4$ in its image for suitable based loops. Since $T_0$ is unipotent it is a polynomial in $T_0^4$. Irreducibility follows on the cover too. The continuations of \eqref{normal} therefore span four dimensions. Lemma~\ref{rank} gives equality throughout.
\end{proof}

\section{The projected graph and its Abel--Jacobi map}\label{graph}
We use singular cohomology with rational coefficients, writing $H^k$ for $H^k(-,\Q)$ unless coefficients are indicated. For a homologically trivial rational codimension-four cycle on a smooth projective sevenfold, our Abel--Jacobi functional evaluates a class in $F^4H^7_\C$ by integration on a rational bounding chain, modulo rational periods. This is the chain convention, without an extra Tate factor. We will take differences with compatible choices of chains.

\begin{lemma}\label{eigen}
The correspondence $e$ of \eqref{projector} is a self-transpose idempotent. It kills the cohomology of $A$ outside degree four. In degree four it cuts out the rational Hodge structure
\[
         M_\C=\C[\eta]\oplus\C[\overline\eta].
\]
For $x\in S$, the graph $Z_x$ is homologically trivial.
\end{lemma}
\begin{proof}
Formula \eqref{projector} is the sum of the two character projectors for which the four rotations act respectively by $i,i,i,i$ and $-i,-i,-i,-i$. Inverting the automorphisms exchanges the two projectors. On each copy of $E$ the two nonreal eigenvalues occur in degree one only, once each. Künneth gives the assertion about $M$. The map $j_x^*:M\to H^4(Y_x)$ vanishes since a threefold has no forms of types $(4,0)$ and $(0,4)$. By the Künneth formula for the class of a graph and the self-transpose property, the cohomology class of $Z_x$ represents just this restriction with the other summands zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Transport \eqref{normal} to the given interval. Work in a differentiable trivialisation of the family along a compact subinterval, and represent $\alpha_x$ by a single fixed closed form $\alpha$ in that trivialisation. The form $\eta\wedge\alpha$ represents a class in $F^4$ since $\eta$ is holomorphic of degree four. Changing the representative of $\alpha$ by an exact form changes the integral by a boundary term which vanishes because the pullback of $\eta$ to each graph is zero.

Start with a bounding chain for $Z_{x_{\rm b}}$ and add the trace of the moving projected graphs, oriented by the interval first. This gives a bounding chain at $x$. The integration form is constant on the trivialised product. Consequently the difference of the two lifted values is the integral over that trace. Projecting the graph acts on the test form by $e^*\eta=\eta$. For the unprojected trace the integral is
\[
  \int_{W_{[x_{\rm b},x]}} b^*\eta\wedge\alpha
    =\frac1{64}\int_{x_{\rm b}}^x dv\int_{Y_v}\omega_v\wedge\alpha
    =\frac{(2\pi i)^3}{64}\int_{x_{\rm b}}^x F(v^4)\,dv .
\]
We used \eqref{form} and the specified duality convention. Changing the initial lift by a rational period changes both endpoint evaluations by the same constant under this trivialisation. Lemma~\ref{PF} gives the assertion for a general solution by linearity, with complex coefficients understood after choosing the lifts.

For the cycle of \eqref{normal}, all ambiguities belong to the same countable group of rational periods of $\eta\wedge\alpha$. Indeed the second factor is fixed, and the first factor and the cohomology class of $\alpha$ are topologically trivialised along the interval. The right side of \eqref{ajmain} is injective as a function of the real endpoint, since $F(v^4)>0$. At most countably many points can have vanishing functional modulo rational periods. Exhausting $(0,1)$ by compact intervals proves the last assertion.
\end{proof}

\begin{corollary}\label{griff}
Outside a countable subset of $S(\C)$, the class of $Z_x$ is nonzero in the rational Griffiths group
\[
 \mathrm{Griff}^4(Y_x\times A)_\Q
 =\CH^4(Y_x\times A)_{\mathrm{hom},\Q}/
        \CH^4(Y_x\times A)_{\mathrm{alg},\Q}.
\]
\end{corollary}
\begin{proof}
First arrange that $\alpha_x$ belongs to $\V_x$. Apply the self-transpose projector $\epsilon$ to the dual of the cycle in \eqref{normal}, then discard its component in the kernel of restriction. Both operations are rational and horizontal. The first preserves the pairing with $\omega_x$ by symmetry, and the second does so since the kernel has no $(0,3)$ part. Take the dual cycle of this new class. The proof of \eqref{ajmain} works along any smooth path in $S$, with $dv$ the pullback of the complex differential. On each simply connected coordinate disc reached by continuation, the lifted scalar is a nonconstant holomorphic function. Indeed its derivative is proportional to a continuation of the nonzero germ in \eqref{normal}. Its period ambiguities again form a fixed countable set. Thus the scalar is nonzero modulo rational periods outside a countable set, by taking a countable cover by discs.

Consider the rational Hodge substructure $H_x=\V_x\otimes M$ of $H^7(Y_x\times A)$. We claim that, outside a second countable set, $H_x$ contains no nonzero rational vector of types $(4,3)+(3,4)$. The space $F^3\V$ is a line bundle. Otherwise rank four and Hodge symmetry would give $F^2\V=F^3\V$ of rank two, a flat subbundle by transversality, contrary to irreducibility. On a disc write a nonzero flat rational section of $H$ as
\[
                a\otimes[\eta]+b\otimes[\overline\eta].
\]
Both coefficients are nonzero flat complex sections by reality. Membership in $F^3 H$ requires $b\in F^3\V$. This occurs on a discrete subset of the disc. Indeed the condition is holomorphic, and if it held identically, the line would be flat there and hence everywhere by analytic continuation, again contradicting irreducibility. The claim follows by countability of the rational sections and the cover.

Algebraically trivial cycles are sums of images of degree-zero divisors on smooth projective curves $C$ by correspondences. For a codimension-four correspondence on $C\times(Y_x\times A)$, its transpose induces
\[
                     H_x\longrightarrow H^1(C)(-3).
\]
This is zero at the points under consideration. A nonzero image would give a nonzero substructure of $H_x$ of the excluded types by splitting off the kernel with a polarisation. By functoriality of Abel--Jacobi under correspondences \cite[\S5]{ACMV}, the functional of every algebraically trivial cycle therefore vanishes on $F^4 H_{x,\C}$ modulo rational periods. The test class $[\eta\wedge\alpha_x]$ belongs to this space and has nonzero evaluation outside the two exceptional sets. This proves the assertion.
\end{proof}

\subsection{Relative cohomology}
There is a second description without a choice of bounding chain for a graph. For the map $j_x$ use the cohomology of the mapping cone, with convention
\[
 H^3(A)\longrightarrow H^3(Y_x)\longrightarrow H^4(A,Y_x;j_x)
   \longrightarrow H^4(A)\longrightarrow H^4(Y_x).
\]
The inverse image of $M$ gives an extension of $M$ by $H^3(Y_x)/j_x^*H^3(A)$. The alternating projector for all four $\iota_j$ kills $H^3(A)$, by Künneth. We may thus project the kernel onto $\V_x$. Equivalently one may use the corresponding quotient of the relative mixed Hodge structure. The resulting extension is of $M$ by $\V_x$. As $M^\vee\simeq M(4)$ by the middle pairing on $A$, it has the same coefficient object $\V_x\otimes M(4)$ as the indicated component of the graph normal function.

In this description $(\eta,0)$ is a closed relative form. A rational cycle $\delta_x$ can be replaced by its $\epsilon$-projection without changing the period, since $\epsilon^*\omega=\omega$. Its pushforward to $A$ then vanishes in homology by the same four signs. A bounding chain in $A$ can be continued by adding the swept cycle. Its integral of $\eta$ changes by exactly the right side of \eqref{ajmain}. This verifies the comparison for the component in question.

\section{The character of the source}\label{hodge}
We compute the cohomological invariant to distinguish the graph construction from a Tate extension on the threefold variation alone. We use the standard functorial mixed Hodge structures on cohomology of algebraic variations, the Leray filtration for a smooth projective morphism, and the purity of middle extension cohomology on a projective curve \cite{Deligne,Saito,Zucker}. Write $j:S\hookrightarrow\PP^1_x$ for the inclusion. On a curve, parabolic cohomology equals $H^1(\PP^1_x,j_*\V)$, or equivalently the kernel of the restriction of $H^1(S,\V)$ to punctured neighbourhoods of the missing points.

\begin{proof}[Proof of Theorem~\ref{obstruction}]
The variation descends on the $z$-line by the cyclic action. Indeed $\rho_1$ covers $x\mapsto ix$, preserves the kernel of restriction and fixes the relative form by \eqref{form}. Take a polarisation invariant under the full finite group by averaging the ample class. The descended system on $U=\PP^1_z\setminus\{0,1,\infty\}$ has the monodromy of \eqref{L} up to duality. Under the finite étale map $S\to U$ the two nonreal eigenspaces of the direct image are twists by the two order-four characters of the cover. This also computes their parabolic cohomology since the covering is finite and the local invariant conditions commute with direct image.

For either twist the invariant dimensions at $0,1,\infty$ are $0,3,0$ respectively. This follows from Lemma~\ref{PF} since the twists have opposite primitive fourth roots as the multipliers at the two ends. For an irreducible rank-four local system on a thrice punctured sphere with no global invariants or coinvariants, the dimension of $H^1$ of its direct image on the sphere is
\[
                4-\sum_{\sigma=0,1,\infty}\dim\ker(T_\sigma-1).
\]
Indeed the compactly supported Euler characteristic on the open curve is $-4$ and the extension adds the three invariant stalks. The degree-zero and degree-two groups vanish by invariants and duality. We obtain one dimension for each nonreal character.

We next identify the two lines, including the Hodge types. The map
\[
      M\ \xrightarrow{\,b^*\,}\ H^4(W)
              \longrightarrow H^4(W_S)
\]
is injective. The first pullback preserves the nonzero holomorphic top form. For the second arrow, classes supported on the removed fibres have no $(4,0)$ or $(0,4)$ part. This is also seen by resolving their union and applying the Gysin description of the kernel, whose classes have Hodge coniveau at least one. Since restriction to the individual fibres kills $M$, its image is in the first Leray step. The affine base has cohomological dimension one for local systems, giving the exact sequence
\[
  0\to H^1(S,R^3\pi_*\Q)\to H^4(W_S)
     \to H^0(S,R^4\pi_*\Q)\to0.
\]
All maps here respect the mixed Hodge structures. In de Rham cohomology \eqref{form} identifies the preimage of $[\eta]$ with
\[
                [dx\otimes\omega]/64=[x\,d\log z\otimes\omega]/256 .
\]
This follows by filtering the de Rham complex by base degree. The displayed representative has precisely one base differential. It takes values in $\V$. The conjugate class is in the same rational summand. The action on the two lines is $i,-i$.

For completeness these classes are parabolic. At zero and infinity there are no local coinvariants in the corresponding twists downstairs. At a root of unity use the original local coordinate $z$ near $1$. For every single-valued local flat dual section, the period of $\omega$ is holomorphic by Lemma~\ref{PF}. Its product with $dx$ has zero integral on a small circle. Pairing with invariant covectors detects the coinvariants, so the local restriction is zero. The dimension calculation now identifies the image of $M$ with the two lines.

The invariant of an admissible extension of $\Q(-p)$ by $\V$ is a morphism of mixed Hodge structures from $\Q(-p)$ to $H^1(S,\V)$, as in \cite[\S2]{Kerr}. To project it onto the parabolic pair, first take the nonreal characters together with the rational projector $(1-\rho_1^2)/2$. In this summand the only remaining local terms occur at the conifold. A class in the parabolic pair itself cannot be a nonzero Tate class, since $M$ has no type $(p,p)$. More generally the weight-four part is exactly the parabolic part. A Tate invariant of weight four therefore has zero projection there, and a different weight cannot induce a map to it on the weight-graded object. This proves the stated obstruction.
\end{proof}

\begin{remark}
The invariant just computed is also seen directly from the family of graphs. Pair its cohomology class on $W_S\times A$ with the pullback of $[\eta]$ and push to $W_S$. The graph formula gives $b^*e^*[\eta]=b^*[\eta]$. Its first Leray component is precisely the class computed above. This describes a nonzero component of an algebraic correspondence with a non-Tate input. It gives no identification with a higher Chow class having a Tate input on $Y_x$ alone.
\end{remark}

\subsection{All constant quotients of weight four}
The two characters already account for the entire lowest weight. This gives a classification in the category of rational admissible variations of mixed Hodge structure with polarisable graded pieces, denoted by $\mathcal A(S)$. The correspondence via topological invariants and its relative-cohomology inverse for normal functions are described in \cite[Eqs.~(2.6), (5.1)]{Kerr}. See also the relative constructions of \cite[\S4]{GKS}. The extra information here is the identification of the full coefficient space and of an extension on the fixed fourfold realising the identity of that space.

\begin{theorem}\label{classify}
The pullback and edge map induce an isomorphism
\[
             \iota:M\xrightarrow{\ \sim\ }H^1_{\parab}(S,\V)
                          =W_4 H^1(S,\V).
\]
For every pure polarisable rational Hodge structure $B$ of weight four, regarded as constant on $S$, the connecting morphism induces
\[
  \operatorname{Ext}^1_{\mathcal A(S)}(B,\V)
       \ \simeq\ \operatorname{Hom}_{\rm HS}(B,M).
\]
Up to the common sign convention for the connecting map, its inverse is pullback of the relative extension of Section~\ref{graph}. In particular every such extension with $B=\Q(-2)$ splits. For $B=M$ the group of extensions is a two-dimensional rational vector space identified with $\Q(i)$.
\end{theorem}
\begin{proof}
At zero the monodromy of \eqref{L} is unipotent with a single Jordan block. Indeed its invariant solutions are single-valued with regular singular growth and exponent zero, hence holomorphic, and the recursion gives precisely one. Substitution $f(z)=z^{-1/2}g(1/z)$ gives the same equation for $g$. Thus both monodromies on the fourth-power cover have one invariant dimension. The four other punctures each have three by Lemma~\ref{PF}. The Euler characteristic of the middle extension on the sphere, in ordinary sheaf degrees, is
\[
              (2-6)\cdot4+1+1+4\cdot3=-2 .
\]
Irreducibility kills degrees zero and two, so the injection of Theorem~\ref{obstruction} is an isomorphism. The weight equality is the lowest-weight description of middle extension cohomology \cite{Saito,Zucker}.

For an extension with middle term $\mathcal E$, the connecting map $B\to H^1(S,\V)$ is a morphism of mixed Hodge structures. Its image lies in the indicated weight space. If it vanishes, $H^0(S,\mathcal E)\to B$ is an isomorphism since $H^0(S,\V)=0$. Evaluation of this constant mixed Hodge structure in $\mathcal E$ splits the extension. Here we use the mixed Hodge structure on global sections of an admissible variation and the evaluation morphism, equivalently adjunction for the map to a point in mixed Hodge modules \cite{Saito}. This proves injectivity.

For surjectivity consider the family of mapping cones of $j_x$ over $S$. The two smooth projective families and their algebraic map give an admissible relative variation, by taking the cone of their direct images and its cohomology \cite{Saito}. Take the inverse image of $M$ and push out the kernel to $\V$ as in Section~\ref{graph}. The connecting map for this extension is the edge map up to sign. To see this directly, represent a class of $M$ by a closed four-form on $A$. On inverse images of small contractible discs in $S$ its pullback by $b$ has primitives, since it restricts to zero in cohomology on the fibres. Each form together with one such primitive is a closed relative cochain giving a flat local lift. On overlaps the differences of the primitives represent both the connecting cocycle and the first Leray cocycle, with the sign fixed by the convention for subtracting lifts. Their classes are projected to $\V$. The image computed above already belongs to this summand. Thus pullback along any Hodge morphism $B\to M$ gives the required extension, choosing the common sign once.

Finally $M$ has no classes of type $(2,2)$. Its Hodge endomorphisms are precisely the rational maps preserving the two eigenlines of $\rho_1^*$ on $M_\C$. These form the centraliser of a two-dimensional operator with minimal polynomial $X^2+1$, namely $\Q(i)$.
\end{proof}

This classification is rational and uses the specified base $S$ and weight. It gives no integral index for the image of algebraic cycles. It also leaves open extensions of higher weight that can have nonzero local invariants.

\section{A regular solution at the static endpoint}\label{regular}
The geometric formula gives a primitive modulo a base point. For explicit computation it is useful to have a solution with the required source and a prescribed regularity condition. We treat the two exponents $1/4$ and $1/2$ in a single calculation.

Let $U_0$ be a product of four independent variables with density $dv/(\pi\sqrt{v(1-v)})$ on $(0,1)$. For $0<a<1$ set
\begin{align}
 C_a&=\left(\frac{\sqrt\pi\,\Gamma(a)}{\Gamma(a+1/2)}\right)^4,
 &g_a(z)&=C_a\,\E\frac{(zU_0)^a}{1-zU_0},\label{g}\\
 H_a(z)&=F(z)-g_a(z)/C_a .
\end{align}
Powers take their principal branch and are positive on the positive real axis. The defining integrals are initially taken for $0<z<1$.

\begin{theorem}\label{particular}
The unique solution of $Lg=z^a$ in $z^a\C\{z\}$ is $g_a$. The unique solution of $LH=-z^a/C_a$ bounded at $0^+$ and holomorphic at $1$ is
\begin{equation}\label{H}
                   H_a(z)=\E\frac{1-(zU_0)^a}{1-zU_0}.
\end{equation}
It continues to $\C\setminus(-\infty,0]$.
\end{theorem}
\begin{proof}
The beta integral gives, for real $s>-1/2$,
\[
 \E U_0^s=\left(\frac{\Gamma(s+1/2)}
                    {\sqrt\pi\,\Gamma(s+1)}\right)^4.
\]
Thus $F=\E(1-zU_0)^{-1}$ in the unit disk and, with $(b)_n$ denoting the rising factorial,
\[
     g_a(z)=\frac{z^a}{a^4}\sum_{n\ge0}
             \left(\frac{(a+1/2)_n}{(a+1)_n}\right)^4 z^n .
\]
The ratio of successive coefficients proves the equation and uniqueness in this class. This is the usual Frobenius deformation normalised by the indicial polynomial \cite[Eq.~(3.6)]{Kerr}. The singularity at $zU_0=1$ of the quotient in \eqref{H} is removable. The integrand is bounded uniformly in $0\le U_0\le1$ on compact subsets of the indicated slit plane. This proves continuation.

The bounded homogeneous solutions near zero are multiples of $F$. Indeed the indicial polynomial is the fourth power of the exponent, the coefficient recursion allows just one holomorphic series and the other three Frobenius solutions have logarithms of distinct positive degrees. Stirling's formula gives $h_n^4\sim1/(\pi^2 n^2)$, so $F'(z)$ diverges as $z\to1^-$. No nonzero multiple of $F$ is holomorphic there.
\end{proof}

\subsection{The differential pairing}
Put $\Delta=D+1/2$ and set
\[
 \B(f,g)=\sum_{j=0}^3(-1)^j
  \big((D^jf)(D^{3-j}g)-z(\Delta^jf)(\Delta^{3-j}g)\big).
\]
Since $D(zuv)=z((\Delta u)v+u\Delta v)$, the Lagrange identity reads
\[
              D\B(f,g)=fLg-gLf .
\]
If $Lf=0$ the logarithmic growth at zero gives, on the positive branch,
\begin{equation}\label{primitive}
     \B(f,g_a)(z)=\int_0^z t^a f(t)\frac{dt}{t}.
\end{equation}
No integration constant occurs because all the terms of the concomitant tend to zero.

\begin{corollary}\label{static}
For $a=1/4$ and $0<x,x_{\rm b}<1$,
\[
  G_{19,f}(x)-G_{19,f}(x_{\rm b})=
      \frac{\B(f,g_a)(x^4)-\B(f,g_a)(x_{\rm b}^4)}4 .
\]
If $f$ is holomorphic at $1$, the static normalisation is
\[
  G_{19,f}(x)-G_{19,f}(1)=
      \frac{C_a}4\big(\B(f,H_a)(1)-\B(f,H_a)(x^4)\big),
\]
where $\B(f,H_a)(1)=(Jf)(1)H_a(1)-f(1)(JH_a)(1)$ and $J=D^2+D/2$.
\end{corollary}
\begin{proof}
Substitute $t=v^4$ in \eqref{primitive}. The homogeneous term in $g_a=C_a(F-H_a)$ cancels in the difference because $\B(f,F)$ is constant. At $1$ expanding the powers of $\Delta$ gives the asserted expression.
\end{proof}

Writing $V=U_0^{1/4}$ gives a regular integral for the last formula,
\[
             H_{1/4}(x^4)=\E\frac1{(1+xV)(1+x^2V^2)} .
\]
Expand the two inverse factors geometrically in $1-x$ and $1-x^2$. The ratios have absolute value at most $1/2$ for $0\le x\le1$, since $V/(1+V)$ and $V^2/(1+V^2)$ are at most $1/2$. Truncating each at index $N$ incurs absolute error at most $2^{-N}$ in the product, by the two geometric remainders and the bound one on both factors.

For the branch $f=F$ use the first part of Corollary~\ref{static}. In the normalisation $G_{19,F}(0)=0$, at $x=1/2$ or $\gamma=5/4$ we obtain
\[
 G_{19,F}(1/2)=\sum_{n\ge0}\frac{h_n^4}{(4n+1)2^{4n+1}}
       =0.500395008680012882437519\ \pm10^{-24}.
\]
For the graph increment between the smooth fibres $x_{\rm b}=1/3$ and $x=1/2$, the left side of \eqref{ajmain} divided by $(2\pi i)^3$ is
\[
                      0.002609533170657960774100\ \pm10^{-24}.
\]
These values specify the chosen period component. Computing the impulse or the radiated energy requires the rest of the system, the physical linear combination of periods and the associated boundary constants.

\subsection{The half-root regulator}
The same differential calculation for $a=1/2$ recovers a different geometric object. In the notation of Golyshev and Kerr \cite[\S8, Eqs.~(8.1)--(8.5)]{GK} put $t=z/256$. Their regulator period for the cycle $Z$ on their double cover, paired with $\varepsilon_0$ and divided by $(2\pi i)^3$, is
\[
 \sqrt t\sum_{n\ge0}\binom{2n}{n}^{\!4}\frac{t^n}{n+1/2}
            =\frac1{16}\B(F,g_{1/2})(z).
\]
The equality follows term by term from \eqref{primitive}. Their $Z$ and the graphs $Z_x$ of Theorem~\ref{main} are cycles on different spaces. The source in the gravitational kernel is fixed by $z=x^4$.

There is also a positive integral for this particular solution,
\begin{equation}\label{separable}
 g_{1/2}(z)=\frac{\sqrt z}{16}\int_{\R^4}
                  \frac{dy}{\prod_{j=1}^4\cosh^2(y_j/2)-z}.
\end{equation}
Indeed $\int_\R\cosh^{-2n}(y/2)\,dy=2/(nh_n)$ for $n\ge1$. The moment of the integrand denominator at $z=0$ with exponent $-n$, multiplied by the compact moment $h_n^4$, is exactly $16/n^4$.

\section{Discontinuities of the gravitational period}\label{gravcut}
To analyse the jump of the period and its primitive, write $\mathcal S_\alpha[L]$ for functions
\[
 h(v)=\int_{[0,L]}(1+rv)^{-\alpha}\,d\mu(r),
      \qquad \alpha>0 ,
\]
where $\mu$ is a probability measure. These normalised generalised Stieltjes transforms are holomorphic off $(-\infty,-1/L]$ for $L>0$. They are completely monotone for $v\ge0$, meaning $(-1)^jh^{(j)}(v)\ge0$ for all $j\ge0$. Their Taylor coefficients divided by $(-1)^j(\alpha)_j/j!$ are the moments of $\mu$. Products add orders, since for positive $\alpha_j$ one has
\begin{equation}\label{feyn}
 \prod_j(1+r_jv)^{-\alpha_j}
   =\E\left(1+v\sum_j U_jr_j\right)^{-\sum_j\alpha_j},
 \qquad U\sim{\rm Dirichlet}(\alpha_1,\ldots,\alpha_k).
\end{equation}
Here the density on the unit simplex is proportional to $\prod_j U_j^{\alpha_j-1}$. The identity follows by multiplying gamma integrals and separating the radial variable. We can also raise the order by multiplying by a factor with $r_j=0$.

Use the jump convention $\mathcal J f(t)=(f(t+i0)-f(t-i0))/(2\pi i)$. Write $\mathcal G(z)=G_{19,F}(z^{1/4})$ with the primitive based at zero and with the fourth root positive on the real axis. We take the two continuations from $0<z<1$ past $z=1$ without winding around zero. This continuation concerns the chosen period component. The original velocity parameter has $0<x<1$.

\begin{theorem}\label{gravjump}
For $s>0$ there are representations
\begin{equation}\label{gravJumpEq}
 \mathcal J F(1+s)=\frac{s}{\pi^2}A(s),\qquad
 \mathcal J\mathcal G(1+s)=\frac{s^2}{8\pi^2}B(s),
 \qquad A\in\mathcal S_{3/2}[1],\quad B\in\mathcal S_2[1].
\end{equation}
Both orders are minimal among such positive representations. Moreover
\[
        \lim_{s\to\infty}\mathcal J\mathcal G(1+s)
                   =\frac{C_{1/4}}{4\pi^4}.
\]
\end{theorem}
\begin{proof}
Let $U_0=\prod_{i=1}^4 u_i$ as in Section~\ref{regular} and let $p$ be the density of $1/U_0$. Then $F(z)=\int_1^\infty v p(v)/(v-z)\,dv$, so its jump is $vp(v)$. This is a special case of hypergeometric inversion \cite[Theorem~3]{KP}. To compute the density use $v_0=1$, $v_j=\prod_{i\le j}u_i^{-1}$ and $t_j=v_j-v_{j-1}$. The substitution changes the product of the arcsine densities to
\[
       \frac{\prod_{j=1}^4 t_j^{-1/2}}{\pi^4 v_4\sqrt{v_1v_2v_3}}
          \,dt_1\,dt_2\,dt_3\,dt_4 .
\]
On $\sum t_j=s$, scale to $t_j=sU_j$. The simplex integral gives
\[
 A(s)=\E\prod_{j=1}^3(1+sS_j)^{-1/2},\qquad
 S_j=\sum_{k=1}^jU_k,\quad U\sim{\rm Dirichlet}(\tfrac12,\tfrac12,\tfrac12,\tfrac12).
\]
In particular the density is analytic away from the endpoint and \eqref{feyn} gives the first order.

Since $\mathcal G'=z^{-3/4}F(z)/4$ and $\mathcal G$ is continuous at $1$, we get
\[
 B(s)=2\int_0^1 u(1+su)^{-3/4}A(su)\,du.
\]
The product inside the integral has order $9/4$ in $su$. For any $r\in[0,1]$,
\[
  2\int_0^1 u(1+rsu)^{-9/4}du
        =\E(1+rsV)^{-2},\qquad V\sim{\rm Beta}(9/4,3/4).
\]
Both Taylor series have coefficients $(-r)^j(9/4)_j(2)_j/((3)_j j!)$. This proves the order two assertion. Integrating the jump of the derivative to infinity gives $\E[U_0^{-1/4}]/4$, yielding the stated constant by the beta integral.

Finally $vp(v)$ is the density of $-\log U_0$ evaluated at $\log v$. Each summand $-\log u_i$ has density $\pi^{-1}e^{-w/2}(1-e^{-w})^{-1/2}$ for $w>0$. In the fourfold convolution bound the last factor by a constant times $1+w^{-1/2}$ and integrate on the simplex. Thus $vp(v)=O(v^{-1/2}(1+\log v)^3)$ at infinity. This gives $A(s)=O(s^{-3/2}(1+\log s)^3)$, while $B(s)$ is asymptotic to a positive constant times $s^{-2}$. A positive probability measure on bounded rates always gives $h(s)\ge(1+Ls)^{-\alpha}$, ruling out smaller orders.
\end{proof}

The constant fixing the bounded particular solution at the static endpoint is thereby recovered from the limiting jump of the primitive. For example at $z=3/2$ the jumps of $F$ and $\mathcal G$, in that order, are
\[
          0.037058488142898694603557,\qquad
          0.002080394015965297195358 ,
\]
each with absolute error below $10^{-24}$. Section~\ref{code} gives rational bounds.

\section{The static period and a reciprocal identity}\label{reciprocal}
Use the rapidity $t=-\log x$ so that $\gamma=\cosh t$ and the relative speed in units of the speed of light is $\tanh t$. For $Y(t)=e^{-t} f(e^{-4t})$ equation \eqref{L} becomes, with $\partial=d/dt$,
\begin{equation}\label{rapidODE}
 \begin{split}
       (\partial+1)^4Y-e^{-4t}(\partial-1)^4Y&=0,\\
       Y''''+4\coth(2t)Y'''+6Y''+4\coth(2t)Y'+Y&=0 .
 \end{split}
\end{equation}
The second line is valid for $t\ne0$ on the real axis. The equation is invariant under $t\mapsto-t$. We use the static choice of the first period in \cite[Eq.~(S.40)]{Dr}, denoted here by $U$. Its data in $t$ are
\[
             U(0)=1,\qquad U'(0)=-1,\qquad U''(0)=1.
\]
Indeed, for $h=1-x$, the solution starts with $1-h+h^3/3+h^4/3$. Lemma~\ref{PF} gives a unique holomorphic solution for each set of three initial values. Define $W$ by the data $(0,1,0)$ and $P$ by $(1,0,1)$. The first is odd and the second even by uniqueness, and $U=P-W$. The jump of Section~\ref{gravcut} determines the odd part exactly.

\begin{theorem}\label{recip}
For $t>0$ and $\Re s>-1$ one has
\begin{align}
 W(t)&=\frac{\pi^2}4 e^t\,\mathcal J F(e^{4t})>0,\label{wan}\\
 \int_0^\infty e^{-st}W(t)\,dt&=a(s)^4,
   \qquad a(s)=\frac{\Gamma((1+s)/4)}{2\Gamma((3+s)/4)}.\label{moment}
\end{align}
The primitive $\mathcal K(t)=G_{19}^{[1]}(e^{-t})-G_{19}^{[1]}(1)$ with derivative $-U(t)$ satisfies
\begin{equation}\label{recipG}
    \mathcal K(t)+\mathcal K(-t)
      =\frac{\pi^2}2\mathcal J\mathcal G(e^{4t}),
       \qquad
    \lim_{t\to\infty}\big(\mathcal K(t)+\mathcal K(-t)\big)
      =\frac{C_{1/4}}{8\pi^2}.
\end{equation}
\end{theorem}
\begin{proof}
The right side of \eqref{wan} solves \eqref{rapidODE} by continuation and reflection. By the simplex representation in Theorem~\ref{gravjump}, $A(0)=1$ and $A'(0)=-\tfrac12\sum_{j=1}^3 j/4=-3/4$. Thus the right side has expansion $t+O(t^3)$, proving the identity. Inserting the density $p$ of $1/U_0$ from that theorem and substituting $v=e^{4t}$ gives
\[
       \frac{\pi^2}{16}\int_1^\infty v^{(1-s)/4}p(v)\,dv
                 =\frac{\pi^2}{16}\E U_0^{(s-1)/4}=a(s)^4.
\]
Finally the derivative of the left side of \eqref{recipG} is $2W(t)$ and its value at zero vanishes. The jump of the primitive has the claimed derivative after multiplication by $\pi^2/2$. Taking $s=0$ in \eqref{moment} proves the limit.
\end{proof}

Both $\mathcal K(t)$ and $\mathcal K(-t)$ use the static solution. In particular the left side involves reciprocal values of $x$ for one analytically continued solution. On the right the jump uses the solution chosen at $x=0$. The theorem connects the two choices without identifying them. Theorem~\ref{main} applies to $\mathcal K$ by taking the complex linear combination of periods with the indicated static data, initially at a smooth base point. The limit of the primitive at the singular endpoint exists by holomorphy of $U$.

\subsection{Two other kernels}
The adjacent kernels in \cite[Eqs.~(S.80r), (S.80t)]{Dr} have $x$-derivatives $\varpi_0/(x-1)^2$ and $\varpi_0/(x+1)^2$. With $\varpi_0=U(-\log x)$ their $t$-derivatives are $-U(t)k_\mp(t)$, respectively, where
\[
          k_-(t)=\frac1{4\sinh^2(t/2)},\qquad
          k_+(t)=\frac1{4\cosh^2(t/2)} .
\]
Thus the derivatives of their reciprocal sums are $2Wk_\mp$. The finite parts at the two ends can be evaluated using the same transform. More precisely,
\begin{align}
 \int_0^\infty W(t)k_+(t)\,dt
     &=\sum_{n\ge1}(-1)^{n-1}n a(n)^4,\label{kplus}\\
 \lim_{\epsilon\downarrow0}
 \left(\int_\epsilon^\infty W(t)k_-(t)\,dt+\log\epsilon\right)
     &=1+\sum_{n\ge1}\left(na(n)^4-\frac1n\right).\label{kminus}
\end{align}
To see this, subtract $t$ from $W(t)$. The difference is $O(t^3)$ at zero and $O(t)$ at infinity by Theorem~\ref{gravjump} and its logarithmic bound. Its product with the positive sum $\sum_{n\ge1}n e^{-nt}=k_-(t)$ is absolutely integrable. This justifies both series after subtraction. The elementary integrals of $t k_+$ and the finite part of $t k_-$ are $\log2$ and $1$, respectively, by integration by parts. This proves \eqref{kplus}--\eqref{kminus}. The finite part specifies a subtraction for the reciprocal sum, independent of any convention for the integration constants of the individual kernels.

\section{An even basis and its connection coefficients}\label{even}
We construct the two even solutions by Mellin inversion. Besides giving the connection to the large-rapidity expansion, this gives an exact determinant identity for the integrals entering the change of basis. For $j=0,1,2$ let
\begin{equation}\label{mb}
 B_j(s)=a(s)^2a(-s)^2\sec^j(\pi s/2),\qquad
 E_j(t)=\frac1{2\pi i}\int_{-i\infty}^{i\infty}e^{st}B_j(s)\,ds .
\end{equation}
All three integrals converge absolutely for real $t$ by Stirling's formula. The functions $E_1,E_2$ are even and analytic in the respective strips $|\Im t|<j\pi/2$. Write $Z_j=E_j(0)$ and $\lambda_j=-E_j''(0)/Z_j$ for $j=1,2$.

\begin{theorem}\label{det}
The functions $E_1,E_2$ form a basis of the even holomorphic solutions at zero. They satisfy
\[
 0<\lambda_2<\lambda_1<1,\qquad
 Z_1Z_2(\lambda_1-\lambda_2)=\frac1{4\pi},\qquad
 W(t)=4E_2(t)-2E_0(t)\quad(t>0).
\]
Consequently
\begin{equation}\label{pq}
      P=pE_2-qE_1,\qquad
      p=4\pi Z_1(1+\lambda_1),\qquad
      q=4\pi Z_2(1+\lambda_2).
\end{equation}
\end{theorem}
\begin{proof}
The gamma recurrence gives $B_j(s+4)=((s+1)/(s+3))^4 B_j(s)$. In the strip $-4\le\Re s\le0$ the only pole is at $-1$, of order $j+2$. The zero from $a(s)^2$ at $-3$ cancels the possible pole there. For $j=1,2$ shift the contour in $(\partial+1)^4 E_j$ to $\Re s=-4$. The factor $(s+1)^4$ removes the pole and the recurrence proves \eqref{rapidODE}. The strict inequalities follow from the positive Fourier weights $B_j(iy)$. Passing from $j=1$ to $j=2$ multiplies the weight by the strictly decreasing function $\operatorname{sech}(\pi |y|/2)$, decreasing the mean of $y^2$. Also $|a(iy)|$ decreases strictly for $y>0$ by the gamma product, since each squared ratio contributes a factor
\[
 \frac{1+y^2/(4n+3)^2}{1+y^2/(4n+1)^2},\qquad n\ge0.
\]
The mean of $y^2$ for the weight $\operatorname{sech}(\pi y/2)$ alone is one by its Fourier transform $2\operatorname{sech}t$, obtained for instance by the beta integral. This proves $\lambda_1<1$.

The reflection formula gives $a(-s)/a(s)=\sin(\pi(1+s)/4)/\sin(\pi(1-s)/4)$ and hence
\[
         a(s)^4+a(-s)^4=4B_2(s)-2B_0(s).
\]
Fourier inversion of \eqref{moment} identifies the left side with the even reflection of the positive half of $W$ under the inverse transform. This proves the last formula at positive $t$.

For the determinant use $S(t)=\sinh(2t)$. The second line of \eqref{rapidODE} multiplied by $S$ has self-adjoint form $(SY'')''+2(SY')'+SY$. For solutions $f,g$ the constant pairing is
\[
  f(Sg'')'-f'Sg''+Sf''g'-(Sf'')'g+2S(fg'-f'g).
\]
At zero its value on $E_1,E_2$ is $2Z_1Z_2(\lambda_1-\lambda_2)$. At infinity write $E_j(t)=e^{-t}P_j(t)+O(e^{-4t})$ by shifting the contour once. This holds through three derivatives for $j=1,2$. With $X=t+2\log2$, the residues at $s=-1$ give
\begin{equation}\label{leading}
  P_1=\frac2\pi\left(\frac{X^2}2+\frac{\pi^2}{24}\right),\qquad
  P_2=\frac4{\pi^2}\left(\frac{X^3}6+\frac{\pi^2}{12}X+\frac{\zeta(3)}8\right).
\end{equation}
Indeed, at $s=-1+u$, the logarithm of $(\pi^2/4)u^4B_2(s)$ is
$2u\log2+\pi^2u^2/12+\zeta(3)u^3/8+O(u^4)$ by the Taylor expansion of the log gamma function at $1,1/2$. For $B_1$ multiply $B_2$ by $\sin(\pi u/2)$. Substituting into the pairing, its limit is
\[
     \tfrac12(P_1P_2'''-P_1'P_2''+P_1''P_2'-P_1'''P_2)
                  =\frac1{2\pi}.
\]
This proves the determinant. Solving for the value and the second derivative of $P$ at zero gives \eqref{pq}.
\end{proof}

\begin{corollary}\label{limit}
The static primitive has the high-energy limit
\[
      \mathcal K(+\infty)=a(0)^4(1-(p-q)/2).
\]
\end{corollary}
\begin{proof}
Each $E_j$ for $j=1,2$ is integrable by \eqref{leading} and even, so its integral on the positive half-line is $B_j(0)/2=a(0)^4/2$. Use $\mathcal K'=W-P$ and \eqref{moment}.
\end{proof}

\subsection{Residue series away from the static point}
We record an expansion with geometric convergence on compact subsets of $t>0$. Put $d_n=4^{-n}\binom{2n}n$, $\Delta_{j,k}=(k-\frac12)^{-j}-k^{-j}$ and
\[
 \ell_n=2\log2-\sum_{k=1}^n\Delta_{1,k},\qquad
 b_n=\frac{\pi^2}{12}-\frac18\sum_{k=1}^n\Delta_{2,k},\qquad
 c_n=\frac{\zeta(3)}8-\frac1{48}\sum_{k=1}^n\Delta_{3,k}.
\]
For $X_n=t+\ell_n$, define the polynomials
\begin{align*}
 P_{0,n}&=X_n,\qquad
 P_{1,n}=\frac2\pi(X_n^2/2+b_n-\pi^2/24),\\
 P_{2,n}&=\frac4{\pi^2}(X_n^3/6+b_nX_n+c_n).
\end{align*}
Then for $j=0,1,2$,
\begin{equation}\label{residues}
           e^t E_j(t)=\sum_{n\ge0}d_n^4 e^{-4nt}P_{j,n}(t).
\end{equation}
Indeed shifting successively in \eqref{mb} gives the expansion at $s=-4n-1+u$ by multiplying the initial Laurent expansion by
$\prod_{k=1}^n((k-1/2-u/4)/(k-u/4))^4$. The constant factor and the first three log coefficients give the stated polynomials. The vertical integrals left on $\Re s=-4N$ have absolute value bounded by $e^{-4Nt} E_j(0)$, since the shift multiplies the integrand on the imaginary axis by factors of modulus at most one. Stirling's formula on each finite strip removes the horizontal integrals. Absolute locally uniform convergence of the differentiated series follows from the bounded coefficients.

\section{A pole of the static structure series}\label{structure}
The structure series in \cite[Eq.~(15)]{Dr} is the reciprocal of the Euler derivative of a ratio of periods, in the convention of \cite[Appendix~B, Eqs.~(B.4)--(B.5)]{Sauer}. It affects the use of a local basis for numerical continuation. We specify the local data here because the distinction between two choices of companion matters. Write
\[
  \alpha(Y,V)=\frac{Y^2}{x(YV_x-Y_xV)}
             =\frac{Y^2}{Y'V-YV'},\qquad
             {}'=\frac d{dt},\quad x=e^{-t}.
\]
Adding a constant multiple of $Y$ to $V$ leaves the quotient unchanged. The first-period series and the structure series in \cite[Eq.~(S.40)]{Dr} prescribe
\begin{equation}\label{chart}
  Y=U,\qquad
  \alpha=1-2h+2h^2-\tfrac13h^3+\tfrac12h^4+O(h^5),
       \qquad h=1-x .
\end{equation}
With $V(0)=0$ in rapidity, the constant and linear terms force $V'(0)=-1$ and $V''(0)=0$. Hence the companion is $-W$ and
\begin{equation}\label{alpha}
           \alpha_{\rm st}=\frac{U^2}{D_0},\qquad
           D_0=UW'-U'W=PW'-P'W.
\end{equation}
The recursion below checks \eqref{chart} through degree four.

\begin{remark}\label{conventions}
We use the first and third series of the specified arXiv version of (S.40). Its displayed second period starts at $1-h^2/2+O(h^3)$. Substituting this and $U=1-h+O(h^3)$ in (15) gives constant term $-1$ for the quotient, whereas the third series has $+1$. Thus the three printed series cannot simultaneously specify (15). All statements about the static structure series refer to the explicit choice \eqref{chart}. They concern its analytic continuation, irrespective of the basis or patches used in an implementation of the scattering calculation.
\end{remark}

\begin{theorem}\label{onepole}
The period $U$ is positive for all $t\ge0$. The function $\alpha_{\rm st}$ has exactly one pole on $t>0$, and the pole is simple. Its parameters, each with absolute error below $10^{-19}$, are
\begin{align*}
     t_*&=1.3961861476543275107, & x_*&=0.2475392440674463520,\\
     \gamma_*&=2.1436513659715302449,& \tanh t_*&=0.8845244856524239904 .
\end{align*}
In particular the Taylor radius in $1-x$ of the static structure series is at most $1-x_*$. The scalar equation and the primitive of the first period are regular at $x_*$.
\end{theorem}

\begin{proof}
We give a computer-assisted proof with rational interval operations. The finite tests are in the function \texttt{rapidity} in the accompanying code. We first specify the exact recursions and the bounds on the infinite tails.

\emph{Static interval.}
Write $2t\coth(2t)=\sum_{j\ge0}H_j t^{2j}$ and $Y=\sum_{k\ge0} y_k t^k$, with negative subscripts set to zero. Series division gives $H_0=1$ and
\[
 H_j=\frac{4^j}{(2j)!}-\sum_{l=1}^j\frac{4^l H_{j-l}}{(2l+1)!}.
\]
For $n\ge3$ the second line of \eqref{rapidODE} becomes
\begin{equation}\label{tailstatic}
\begin{split}
 n(n-1)^2(n-2)y_n
   ={}&-\big(6(n-2)(n-3)+2(n-2)\big)y_{n-2}-y_{n-4}\\
 &-2\sum_{\substack{j\ge1\\k=n-2j\ge3}}
        H_j(k-2)\big(k(k-1)y_k+y_{k-2}\big).
\end{split}
\end{equation}
For $U$ and $W$ the first sixteen coefficients have absolute value at most one. The product formula for $\sinh$ gives $|H_j|=2\zeta(2j)(2/\pi)^{2j}$ for $j\ge1$. Hence $\sum_{j\ge1}|H_j|\le16/5$. For $n\ge16$ one has
\[
  6n^2+2n+1+\tfrac{32}5(n^3+n)<n(n-1)^2(n-2).
\]
Induction proves the coefficient bound at every index. On $[0,3/4]$ truncating after $320$ gives absolute error below $10^{-33}$ for orders zero through two, using the geometric majorant starting with $321^2(3/4)^{319}$. The ratio is at most $(3/4)(322/321)^2$. On each of the $48$ subintervals of length $1/64$, interval Horner evaluation with these errors gives $U>0$ and $D_0>0$.

\emph{Connection at $3/4$.}
In \eqref{residues}, $0\le\ell_n\le2$, $0\le b_n,c_n\le1$ by the sums over odd and even integers. For $e^tE_j$, $e^tU$ and $e^tW$ the absolute contribution of index $n$, including either of the first two derivatives, is bounded by
\begin{equation}\label{nonstatic}
           10^4(n+1)^2(1+t)^3 e^{-4nt},\qquad t\ge3/4 .
\end{equation}
Indeed differentiate the stated degree-three polynomials with $\partial-4n$ and use $d_n\le1$. For $U$ this estimate uses $14<p<15$ and $10<q<11$, which we obtain first using only $E_1,E_2$ and the static interval. For $n\ge40$ the majorant decreases in $t$. Its sum there is below $10^{-35}$ using $e^{-3}<1/20$ and an upper bound of $1/2$ on the ratio. Match the value and derivative of $e^t(U+W)$ to $p e^tE_2-qe^tE_1$ at $t=3/4$. The determinant interval excludes zero, and the solution gives
\[
 p=14.2975029685534246116,\qquad q=10.3997376780667657199 ,
\]
each with error below $10^{-19}$. The code retains the narrower intervals from the solve.

\emph{Remaining compact interval.}
Set $u=e^tU$, $w=e^tW$, $d=uw'-u'w=e^{2t}D_0$. For each index use the polynomial combination
\[
 d_n^4\big((p-4)P_{2,n}-qP_{1,n}+2P_{0,n}\big),\qquad
 d_n^4\big(4P_{2,n}-2P_{0,n}\big),
\]
respectively for $u,w$. Evaluate the polynomials and their images under $\partial-4n$ and $(\partial-4n)^2$ on each interval, then use Horner evaluation in $e^{-4t}$ and add the tail bound. Subdivide a test interval into equal halves whenever a required strict inequality remains undecided. The following bounds hold on the $73$ resulting intervals.
\[
\begin{array}{c|c}
 [3/4,11/8]& u>0,\quad d>0\\
 {[11/8,3/2]}& u>0,\quad uw''-u''w<0\\
 {[3/2,10]}& u>0,\quad d<0 .
\end{array}
\]
The middle expression is $d'$, proving exactly one simple zero in this region. A further $84$ sign-certified bisections give the reported parameters.

\emph{Infinite interval.}
Write $u_0,w_0$ for the index-zero polynomials just used. In powers of $t-10$ both $u_0$ and $u_0'w_0-u_0w_0'$ have strictly positive coefficients and constant term greater than one. The degree-five terms in the latter cancel identically. For $t\ge10$, \eqref{nonstatic} bounds each discarded sum from index one by $5\cdot10^4(1+t)^3 e^{-4t}$. The error in the determinant is thus at most $10^{10}(1+t)^6e^{-4t}<1$, by multiplying the bounds and using the index-zero estimate as well. This gives $u>0$ and $d<0$ on the remaining interval. The asserted pole and Taylor bound follow. Equation \eqref{rapidODE} is ordinary at $t_*$, which proves regularity of its solutions and their local primitives.
\end{proof}

\subsection{The nearest singularity of the static series}
A real pole only gives an upper bound on the Taylor radius. We count complex zeros of the denominator before changing from rapidity to $h=1-x$.

\begin{theorem}\label{radius}
The only singularity of the static structure series in $|h|\le753/1000$ is the simple pole at $h_*=1-x_*$. Its Taylor radius at $h=0$ is exactly
\[
                 h_*=0.7524607559325536480\ \pm10^{-19}.
\]
Writing $D_0'$ for a rapidity derivative, one has
\[
 [h^n]\alpha_{\rm st}
  =-\frac{x_*U(t_*)^2}{h_* D_0'(t_*)}\,h_*^{-n}
       +O((1000/753)^n).
\]
In particular these coefficients are eventually positive.
\end{theorem}
\begin{proof}
For both series in \eqref{tailstatic}, put $R=3/2$. We first strengthen the bound to $|y_n|R^n\le R$. The code checks it through index $99$. For the induction, $\sum_{j\ge1}|H_j|R^{2j}<36$ since $(3/\pi)^2<0.914$ and $2\zeta(2)<10/3$. The required estimate for $n\ge100$ is
\[
 (6n^2+2n)R^2+R^4+72(n^3+nR^2)<n(n-1)^2(n-2),
\]
which follows by dividing by $n^3$ and comparing at $100$.

The function $D_0=PW'-P'W$ is even. Write $D_0(t)=d(t^2)$ and let $d_<$ be the part through degree $159$ in $s=t^2$. Put $b=49/25$ and use the coefficient norm $\|f\|_b=\sum|f_k|b^k$. From $D_0=UW'-U'W$ the absolute coefficient at $t^m$ is bounded by $R^{1-m}(m+2)(m+1)$. Therefore
\[
 \|d-d_<\|_b\le
 \frac{R\cdot322\cdot321(14/15)^{320}}
      {1-(14/15)(323/321)}<\frac7{10000}.
\]
Let $a=513/1000$ and truncate $(1-as)/d_<(s)$ after degree $22$, calling the resulting polynomial $J$. Since $d_<(0)=1$ this uses rational series division. The two finite checks in \texttt{radius} are
\[
  \|J\|_b<5/2,\qquad \|Jd_<-(1-as)\|_b<1/5000 .
\]
Their combined error on $|s|=b$ is less than $ab-1$. Rouché's theorem gives exactly one zero of $Jd$ inside this circle and none on it. Theorem~\ref{onepole} places a zero of $d$ at $t_*^2$ inside. This accounts for the full count.

On $|h|\le753/1000$ the branch $t=-\log(1-h)$ satisfies $|t|\le-\log(247/1000)<7/5$. The only candidates are $t=\pm t_*$. The negative value gives $|h|=e^{t_*}-1>1$. The positive one gives the pole since $U(t_*)>0$. Its residue in $h$ is $x_*U(t_*)^2/D_0'(t_*)<0$. Subtract the polar part and apply Cauchy's estimate on the indicated circle.
\end{proof}

\subsection{An alternative pair on the real interval}
For the pair at $x=0$ the structure series stays finite throughout $0<x<1$. Indeed set $z=x^4$ and use
\[
 Y=xF(z),\quad V=x\left(\log x\,F(z)+\sum_{n\ge1}d_n^4 L_nz^n\right),
 \qquad L_n=\sum_{k=1}^n\left(\frac1{k-1/2}-\frac1k\right).
\]
Differentiating the coefficients of $z^\lambda\sum_{n\ge0}((1/2+\lambda)_n/(1+\lambda)_n)^4z^n$ at $\lambda=0$, and dividing by four, gives this second solution. Its data are those of \cite[Eq.~(S.39)]{Dr}. With probabilities $d_n^4 z^n/F(z)$ on $n\ge0$ and $L_0=0$ one has
\[
     \alpha(Y,V)^{-1}=x\frac d{dx}(V/Y)
                      =1+4\,{\rm Cov}(n,L_n)>1 .
\]
Strict positivity of the covariance follows by taking two independent copies and using strict monotonicity of $L_n$. Thus the pole is specific to the static choice. A change of pair in the differential system also requires matching the basis and its integration constants.

\section{Local regularisation of the auxiliary integrals}\label{aux}
The structure series enters an ordered list of twenty auxiliary functions in \cite[Supplement, Eqs.~(S.80a)--(S.80t)]{Dr}. We describe the local consequences of \eqref{alpha} for this list. The analysis concerns the auxiliary differential equations. The scattering impulse, radiated energy and recoil require additional coefficients and boundary conditions.

Put $A=x/(x^4-1)$, $g=1/\alpha_{\rm st}$ and use subscripts $x$ for derivatives. The K3 function $K_3=4K(1-x^2)^2/\pi^2$ is positive and analytic at $x_*$. The first and third equations read
\[
     (G_1)_x=\frac{-96x(x^4+1)D_0}{(x^4-1)^2},
        \qquad (G_3)_x=-A G_1 U^2/D_0^2 .
\]

\begin{theorem}\label{regularise}
At $x_*$ all the auxiliary functions except possibly $G_2,G_3,G_8,G_{12},G_{15}$ are holomorphic. The primitives $G_2,G_3$ are meromorphic with at most simple poles, independently of their constants and that of $G_1$. The primitive $G_8$ has a nonzero logarithmic term if $G_1(x_*)\ne0$. With the local choice $G_1(x_*)=0$, every $G_j$ except $G_2$ extends holomorphically there and $gG_2$ also extends holomorphically. In this choice $G_2$ has a simple pole. For arbitrary constants the local variation around a positive loop, denoted by $\Delta$, satisfies $\Delta^2G_j=0$ for every $j$. Its only potentially nonzero entries are given in \eqref{auxjump}.
\end{theorem}
\begin{proof}
The constant pairing used in Theorem~\ref{det} vanishes on $U,W$ by their initial values. In terms of $D_0$ this says
\[
 D_0''+\left(\frac{S'}S-2\frac{U'}U\right)D_0'
                  +2(1+U''/U)D_0=0,\qquad S=\sinh(2t).
\]
Indeed $U'W''-U''W'=(U'D_0'-U''D_0)/U$. Changing to $x$ at the simple zero gives
\[
       \frac{(D_0)_{xx}}{(D_0)_x}=\frac{A_x}A+2\frac{U_x}U .
\]
It follows that $A U^2/D_0^2$ has vanishing residue. Also $(G_1)_x$ vanishes there. Thus $(G_3)_x$ has zero residue and at most a double pole. The coefficient of $(x-x_*)^{-1}$ in $G_3$ is $(A G_1 U^2/(D_0)_x^2)(x_*)$.

Write $\chi=(\alpha_{\rm st})_x/\alpha_{\rm st}$ and
\[
 C=\frac{2(5x^8+28x^6+262x^4+28x^2+5)}{3x(x^4-1)},\qquad
 B=\frac{16(7x^8+136x^6+42x^4+136x^2+7)}{3(x^4-1)^2}.
\]
Up to holomorphic terms, (S.80b) reads
\[
       (G_2)_x=B U^2\chi-CU^2\chi^2+G_1(G_3)_x .
\]
Here $\chi=-1/(x-x_*)+(U_x/U-A_x/(2A))(x_*)+O(x-x_*)$. The residue is $-U^2(B+C_x+C A_x/A)$ at the point, which vanishes by direct polynomial expansion. For $G_1(x_*)=0$ the double-pole coefficient is $-C(x_*)U(x_*)^2\ne0$.

In (S.80d) the only term involving $G_2$ is $gG_2/x$, which is regular. The remaining factors involving $\alpha_{\rm st}$ are $g$ or $-g_x$. Similarly $gG_3$ is regular in (S.80g). Equation (S.80h) gives $(G_8)_x=-K_3 G_3 U g_x$. Thus $G_8-r\log(x-x_*)$ is holomorphic for
\[
 r=-\left.K_3 U g_x\,\frac{A G_1 U^2}{(D_0)_x^2}\right|_{x=x_*}.
\]
The other right sides through (S.80k) are holomorphic. Among the remaining equations only (S.80l) and (S.80o) involve $G_8$ or a positive power of $\alpha_{\rm st}$. In both equations $G_3$ occurs only through $gG_3$. Modulo holomorphic functions the two derivatives are
\[
 (G_j)_x\equiv P_jG_8+Q_j\,\frac{K_3G_1}{Ug},\qquad
 \begin{array}{ll}
 P_{12}=\dfrac{9x^4-10x^2-3}{32x^2},&
 Q_{12}=-\dfrac{(x^2-3)(3x^2-1)}{32(x^4-1)},\\[4pt]
 P_{15}=\dfrac{3(3x^4+1)}{8x^2},& Q_{15}=-\dfrac38.
 \end{array}
\]
No later derivative uses $G_{12}$ or $G_{15}$. Set $R_j=(Q_jK_3G_1/(Ug_x))(x_*)$. The second term has at most a simple pole of residue $R_j$. Integrating the first by parts, its logarithmic coefficient is $r\int_{x_*}^x P_j(v)\,dv$, since this primitive vanishes at the centre. Consequently
\begin{equation}\label{auxjump}
 \frac{\Delta G_8}{2\pi i}=r,\qquad
 \frac{\Delta G_j}{2\pi i}= R_j+r\int_{x_*}^x P_j(v)\,dv
 \quad(j=12,15).
\end{equation}
These are single-valued holomorphic germs, so a second variation vanishes. All three variations vanish together precisely when $G_1(x_*)=0$. In this case $G_1$ vanishes to order two and $G_3$ is regular.
\end{proof}

The local choice in Theorem~\ref{regularise} is useful for continuing these primitives. It does not prescribe the physical boundary constants. A pole of a basis function at an ordinary point of the scalar period equation supplies no evidence for a singularity of a scattering observable.

\section{Code and reproducibility}\label{code}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935168}{10.5281/zenodo.25935168}. The archive README lists the scripts and gives the commands for reproducing the checks.

The companion file \texttt{verify.py} runs with Python 3.10 or later and uses only the standard library. Execute \texttt{python -B verify.py} with assertions enabled. The expected output is in \texttt{results.txt}. All bounds use rational centres and rational radii.

The program multiplies the numerator of \eqref{projector} in the group algebra of $(\Z/4)^4$, checks the transpose and evaluates the projector on all $256$ characters. It verifies the polynomial identities for the bilinear kernel and the endpoint in Corollary~\ref{static}.

For gravity the code evaluates the primitive at $x=1/2$ by the series in Section~\ref{regular} and separately by the two Euler jets in the concomitant. After removing the initial factor the series coefficients decrease. For derivative order $j\le3$, shift $\beta=0,1/4$ and index $n\ge41$, the ratio of the next term to the current one is at most
\[
                \frac1{16}\left(\frac{42+\beta}{41+\beta}\right)^j .
\]
The interval for the difference contains zero and has absolute value below $10^{-38}$. The value at $1/3$ needed for \eqref{ajmain} is enclosed by the direct series. For Theorem~\ref{gravjump} the ratios $S_j/S_{j+1}$, with $S_4=1$, are independent beta variables of parameters $(j/2,1/2)$ by triangular substitution in the Dirichlet integral. Starting with $L_0=1$, multiply $L_{j-1}$ by $(1+s)^{-1/2}$, then multiply coefficient $k$ by $(j/2)_k/((j+1)/2)_k$ to obtain $L_j$. This averages the product over the next ratio, so $L_3=A$. Multiplication by $(1+s)^{-3/4}$ followed by scaling coefficient $k$ by $2/(k+2)$ gives $B$. The truncation at $128$ at $s=1/2$ uses the tail of the binomial majorant of the corresponding order.

For the static data the code uses exact rational coefficients in \eqref{tailstatic}, followed by interval arithmetic with endpoints rounded outwards to multiples of $10^{-64}$. At $t=\log2$ it gives
\[
 G_{19}^{[1]}(1)-G_{19}^{[1]}(1/2)
       =0.513860158266061662969648\ \pm10^{-24},
\]
with the first period of \eqref{chart}. This fixes a difference of primitives and requires no absolute integration constant.

The interval tests for Theorem~\ref{onepole} use the alternating arctangent expansion in Machin's formula for $\pi$, the series for $2\operatorname{arctanh}(1/3)$ for $\log2$, and
\[
 \zeta(3)=\frac43\sum_{k\ge0}2^{-k-1}
         \sum_{j=0}^k(-1)^j\binom kj(j+1)^{-3}.
\]
Indeed the inner sum is the integral of $(1-v)^k\log^2(v)/2$ from zero to one. It lies in $[0,1]$ and summing gives the alternating zeta integral. The cutoff at $k=209$ has error below $10^{-60}$. For real $|u|\le1$ a degree-$51$ exponential polynomial has error at most $3/52!$. To enclose $e^{-4t}$ on $[3/4,10]$ evaluate at $u=-t/16$ and raise to the 64th power. The certificate relies on no floating-point sign decisions.

The function \texttt{radius} reuses the first $321$ coefficients of both static series. It constructs the even determinant, multiplies by the rational polynomial $J$ and checks the two coefficient norms and tail estimate in Theorem~\ref{radius}. The identification of the cycle and the Hodge structures uses the geometric arguments of Sections~\ref{fibration}--\ref{hodge}.

\section{Open questions}
The rational projector in \eqref{projector} involves powers of two. What is the index of the integral lattice generated by the graph and its rotation in the parabolic lattice of Theorem~\ref{classify}? This requires comparing integral cycles on the open model, its resolution and the fixed abelian variety.

Theorem~\ref{radius} determines the nearest pole of the specified static series. A basis extending across that point is available at zero. Can the matching matrix for the full system be written using the even periods, their derivatives and explicit iterated integrals? For the physical boundary data the first issue is to trace the additive constant of $G_1$ through this change of basis. The cancellation problem for radiated energy also involves coefficients of the master integrals. It cannot be settled by the location of a pole in a single ratio of periods.

\end{document}